\documentclass[10pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[letterpaper,textwidth=6.55in,textheight=8.95in,centering,headheight=14pt]{geometry}
\usepackage[hidelinks]{hyperref}

\title{Automorphism groups of curves over finite fields growing faster than the genus}
\author{Axiom Math}
\subjclass[2020]{Primary 14H37; Secondary 11G09, 11G20, 14H30}
\keywords{Automorphisms of curves, finite fields, splitting curves, Drinfeld modules, wild ramification, curve correspondences}
\date{}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\cN}{\mathcal N}
\newcommand{\cO}{\mathcal O}
\newcommand{\cV}{\mathcal V}
\newcommand{\dbar}{\bar{\mathfrak d}}
\newcommand{\Ybar}{\bar Y}
\newcommand{\perf}{\mathrm{perf}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\diag}{diag}

\setlist{nosep,leftmargin=*}
\allowdisplaybreaks[2]
\begin{document}
\begin{abstract}
We prove that over every finite field $\F_s$ there are curves of genus $g\to\infty$ whose groups of $\F_s$-rational automorphisms have order at least $(2\sqrt s+o(1))\,g\,s^{\sqrt{\log_s g}}$. Hence the order of the automorphism group of a curve over a fixed finite field is not bounded by the genus times any fixed power of its logarithm, and a conjectured linear bound fails over each finite field. These curves have deck groups $\PGL_m(s)$. In contrast, for every prime $p$ and every rank $r\ge3$ we construct Galois covers of the projective line over $\F_p$ with deck group $\PGL_r(q)$ for infinitely many powers $q$ of $p$, whose genus is comparable to the group order although the wild inertia groups are nonabelian of order at least a constant times $q$. This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $s$ be a power of a prime $p$. For a one-variable function field $F$ over $\F_s$, write $g_F$ for its genus and
\[
 A_s(F)\coloneqq|\Aut(F/\F_s)|.
\]
We require \emph{full constants}: the elements of $F$ algebraic over $\F_s$ form exactly $\F_s$. Equivalently, $F$ is the function field of a smooth projective geometrically integral curve over $\F_s$, and $A_s(F)$ is the order of its group of rational automorphisms, which is finite when $g_F\ge2$. The automorphisms counted in $A_s$ fix $\F_s$ pointwise but need not fix a chosen rational function. In contrast, the \emph{deck group} of a map to the $x$-line must fix $x$ as well.

Ma and Xing \cite[arXiv v1, p.~2, Open Problem~1]{MX} ask how $A_s(F)$ grows with the genus at fixed $s$ and how it should be normalized. Stichtenoth, C.~Xing and Z.~Xing prove linear bounds in the genus for solvable, $p$- and $p$-solvable groups of rational automorphisms \cite[Theorems~4.6, 4.10 and~6.5]{SXX}, and they propose \cite[\S7, Conjecture~7.1]{SXX} that for every $s$ there is a constant $C_s>0$ such that
\[
 A_s(F)\le C_s(g_F-1)\qquad(g_F\ge2)
\]
for all such fields. This inequality fails over every finite field.

\begin{theorem}\label{thm:automorphisms}
For each prime power $s$,
\begin{equation}\label{eq:limsup}
 \limsup_{g_F\to\infty}\frac{A_s(F)}{g_F\,s^{\sqrt{\log_s g_F}}}\ \ge\ 2\sqrt{s},
\end{equation}
where the limsup is over fields with full constants $\F_s$. There is a single sequence of these fields, with genera tending to infinity, on which
\begin{equation}\label{eq:polylog}
 \frac{A_s(F)}{g_F(\log g_F)^\kappa}\longrightarrow\infty
 \qquad\text{for every fixed real }\kappa\ge0.
\end{equation}
Here and below $\log$ without subscript is natural.
\end{theorem}

Thus \eqref{eq:polylog} excludes every uniform upper bound of the form $O_{s,\kappa}(g_F(\log g_F)^\kappa)$, and taking $\kappa=0$ disproves the linear bound over each finite field separately. The fields are function fields of explicit curves. For a Galois cover of the line, the genus formula writes $2g-2$ divided by the degree as $-2$ plus a sum of local contributions. In our covers the two branch values each contribute nearly one, and the small positive excess of their sum over two determines the order of growth. Passing to the quotient by scalars reduces this excess by $(s-2)/N$ in the notation below.

\begin{theorem}\label{thm:splitting}
Suppose $m\ge4$ and put
\[
 Q=s^{m-1},\qquad N=sQ-1,\qquad \Phi(Z)=Z^N-Z^{Q-1}.
\]
Let $Y=Y_m$ be the smooth projective splitting curve of $\Phi(Z)-x$ over $\F_s(x)$, and let $\Ybar=\Ybar_m$ be its quotient by the scalar subgroup $\F_s^\times$ in the action on the root space of $Z(\Phi(Z)-x)$. Both curves are geometrically integral with full constants $\F_s$. Their maps to $\PP^1_x$ are Galois, with respective deck groups
\[
 G=\GL_m(s),\qquad J=G/\F_s^\times=\PGL_m(s),
 \qquad |G|=s^{m^2}\prod_{i=1}^m(1-s^{-i}),\quad |J|=\frac{|G|}{s-1}.
\]
All geometric deck transformations of these maps are defined over $\F_s$. For $g_Y=g(Y)$ and $g_{\Ybar}=g(\Ybar)$ one has
\begin{equation}\label{eq:normalized-genera}
\begin{aligned}
 \delta_Y\coloneqq\frac{2g_Y-2}{|G|}&=\frac{Q-2}{Q(Q-1)}-\frac1N,\\
 \delta_{\Ybar}\coloneqq\frac{2g_{\Ybar}-2}{|J|}&=\frac{Q-2}{Q(Q-1)}-\frac{s-1}{N}.
\end{aligned}
\end{equation}
Both are positive. As $m\to\infty$ at fixed $s$, both genera tend to infinity and
\begin{equation}\label{eq:limits}
 \frac{|G|}{g_Y\,s^{\sqrt{\log_s g_Y}}}\longrightarrow\frac{2\sqrt{s}}{s-1},
 \qquad
 \frac{|J|}{g_{\Ybar}\,s^{\sqrt{\log_s g_{\Ybar}}}}\longrightarrow 2\sqrt{s}.
\end{equation}
\end{theorem}

Theorem~\ref{thm:automorphisms} follows by applying \eqref{eq:limits} to the curves $\Ybar_m$, since $A_s(\F_s(\Ybar_m))\ge|J|$ and $\log\log g=o(\sqrt{\log g})$. The orders in \eqref{eq:limits} are $g_Y^{1+o(1)}$ and $g_{\Ybar}^{1+o(1)}$, respectively. The deck groups contain the image of the perfect group $\SL_m(s)$, so they lie outside the solvable and $p$-solvable classes covered by the linear bounds of \cite{SXX}.

\subsection{Classes of correspondences}
These covers are also extremal examples for a finiteness problem on correspondences. On a curve $X$ of genus $g$ over an algebraically closed field, take a finite symmetric set of correspondences, called moves, with finite separable projections. A class is the set of points that can be reached from a given point by finite chains of moves. When the classes are finite, write $n$ for the size of the generic class, $d$ for the valency of the set of moves and $\cN=2+2g+R$, where $R$ is the total degree of the differents of the projections. Section~\ref{sec:prelim} gives the precise definitions. In characteristic $p$ the companion paper \cite[Theorem~4.1]{companion-bounds} proves $n\ll_{p,a,d,\varepsilon}\cN^{1+\varepsilon}$ for every $\varepsilon>0$, with $\cN\ll_d1+g$, where $a$ bounds the arithmetic degree of a field of definition.

Theorem~\ref{thm:three-moves} realizes the fibres of the covers of Theorem~\ref{thm:splitting} as the classes of three symmetric moves when $m\ge5$, each the graph of a rational deck transformation, with $R=0$. Consequently (Corollary~\ref{cor:classes}) there are examples over $\F_p$ with $a=1$, $d=3$ and $g\to\infty$ such that
\[
 \log_p(n/g)=\sqrt{\log_p g}+O_p(1).
\]
No fixed power of $\log g$ multiplying $g$ therefore bounds $n$, and the normalized genus $(2g-2)/n$ of these examples tends to zero.

\subsection{Fixed rank}
The companion paper \cite[Theorem~4.1]{companion-bounds} also shows that $n$ is linear in $1+g$ when a simple group at its crossing with threshold $T_p(a,d)$ has bounded rank. For $n>T_p(a,d)$ this is the crossing of \S\ref{sec:classes} (a passage to a quotient of the class graph) with $b=T_p(a,d)$. The next families attain this linear order with growing nonabelian wild inertia, so that the rank, not the size of wild inertia, decides whether the growth is linear.

\begin{theorem}\label{thm:fixedrank}
Fix $p$ prime and $r\ge3$. Put $r_0=r/p^{v_p(r)}$ and
\[
 q=p^f,\qquad f\equiv 1\pmod{\lcm\bigl(r,|(\mathbb Z/r_0\mathbb Z)^\times|\bigr)},\qquad
 J=\PGL_r(q),\quad S=\PSL_r(q).
\]
For each of the two fields
\begin{enumerate}
\renewcommand{\theenumi}{(\roman{enumi})}\renewcommand{\labelenumi}{\upshape\theenumi}
\item\label{item:generic} $K_0=\F_p(T)$ \textup{(}generic characteristic\textup{)},
\item\label{item:special} $K_0=\F_p$ \textup{(}special characteristic\textup{)},
\end{enumerate}
and every sufficiently large such $f$, there exists a regular Galois extension of $K_0(x)$ with group $J$. More precisely, it is a projective torsion field of a single rank $r$ Drinfeld module for each case, independent of $f$. Both the arithmetic and geometric projective images are $J$. Over $K_0^\perf$ the smooth projective geometrically integral model $X$ gives a cover $\pi:X\to\PP^1_x$ with all deck transformations rational. In case~\ref{item:special} this holds over the prime field itself and persists over every fixed finite field of characteristic $p$.

Write $k=\overline{K_0}$, $g=g(X_k)$ and $\delta=(2g-2)/|J|$. At every zero of $h=x^{p^2}-x$ in $k$, the geometric wild inertia $P$ is nonabelian, lies in $S$, and satisfies $|P|\ge c q$. The geometric branch set lies in a fixed finite set, which may contain points other than the zeros of $h$, and
\[
 p^2-2\le \delta\le C.
\]
Here and throughout, the positive constants $c,C$ may depend on $p,r$ and the fixed module but not on the level.
\end{theorem}

Theorem~\ref{thm:classes-fixedrank} adds the class-theoretic description. The graphs of at most four rational deck transformations, and three if $p=2$ or $r\ge5$, generate the fibres of $\pi$ as classes with $a=1$ and $R=0$, so that $n=|J|\asymp\cN\asymp g\asymp q^{r^2-1}$. For every threshold $b$ with $\gcd(r,p-1)\le b<|J|$ the crossing is the regular action itself, and its distinguished factor is $S$, of absolute rank $r-1$. By Corollary~\ref{cor:sharpness} the linear bound of \cite[Theorem~4.1]{companion-bounds} in bounded rank, at its crossing with threshold $T_p(a,d)\ge\gcd(r,p-1)$, is optimal in order, and a uniform lower bound for the normalized genus at a crossing cannot tend to infinity with $\cN$ or with $q$. Corollary~\ref{cor:orders} gives $|P|\gg g^{1/(r^2-1)}$ at the zeros of $h$.

\subsection{Method of proof}
The two constructions exhibit two behaviours of the genus formula. For the splitting curves the root space of $Z(\Phi(Z)-x)$ is an $\F_s$-vector space of dimension $m$. At infinity inertia acts as a Singer cycle, and at zero it contains the full group of shears along a hyperplane. Conjugating these shears by the Singer cycle produces all transvections, so both the geometric and arithmetic monodromy groups are $\GL_m(s)$, and all deck transformations are rational. The local fields at zero and infinity are explicit, which gives the different exponents $Q^2-2$ and $N-1$ and hence \eqref{eq:normalized-genera}. The two local contributions have sum just larger than two, and the excess tends to zero.

In fixed rank we construct covers with nonabelian wild inertia at several prescribed places, so that the normalized genus stays positive as the inertia grows. A single Drinfeld module serves for all levels. Its coefficients are chosen to prescribe the reduction at finitely many places. At the zeros of $h$ an Artin--Schreier unipotent action forces nonabelian wild inertia, at an auxiliary place a stable reduction of rank $r-1$ controls the determinant, and in special characteristic a good fibre at infinity with a prescribed Frobenius polynomial determines the trace field. The adelic openness theorems of Pink--R\"utsche in generic characteristic and of Pink and Devic--Pink in special characteristic give the arithmetic image. Special characteristic needs a separate argument, and only the prime-field module needs the good fibre at infinity. A uniformization of the local modules by lattices, uniform in the level, bounds the normalized different at every branch point through Artin--Schreier equations of bounded pole order. A determinant computation identifies the geometric determinant with $\F_p^\times$, and the congruence on $f$ makes the projective quotient absorb the remaining constant extension.

\subsection{Relation to previous work}
Ma and Xing \cite[Open Problem~1]{MX} ask for the asymptotic scale of rational automorphism groups over a fixed finite field, and Stichtenoth, C.~Xing and Z.~Xing \cite{SXX} prove linear bounds for restricted groups and conjecture a linear bound in general. The splitting curves give the lower scale of Theorem~\ref{thm:automorphisms}. The monodromy groups of the polynomials $\Phi(Z)-x$ were computed by Katz and Tiep \cite[Corollary~4.6, Lemma~5.1 and Theorem~8.1]{KT}. Their polynomial is $-\Phi$, with their field size equal to $s$ and dimension equal to $m$, and the target value is $-x$. They obtain the arithmetic and geometric general linear groups on nonzero vectors over extensions of $\F_s$, and their restriction in dimension two does not apply here. We give an independent proof using precisely the local fields needed for \eqref{eq:normalized-genera}. For the fixed-rank families we use the image theorems of Pink and R\"utsche \cite{PR}, Pink \cite{Pink} and Devic and Pink \cite{DP}, in the form of Kuhn and Pink \cite{KP}, and the uniformization of Fukaya, Kato and Sharifi \cite{FKS}. The families of this paper are examples for the uniform bounds of \cite{companion-bounds}, and none of our arguments depends on those bounds.

\subsection{Organization}
Section~\ref{sec:prelim} collects the facts on covers and local differents and defines classes, crossings and normalized genera. Sections~\ref{sec:local}--\ref{sec:genera} construct the splitting curves and prove Theorems~\ref{thm:splitting} and~\ref{thm:automorphisms}, and Section~\ref{sec:three-moves} realizes their fibres as classes. Sections~\ref{sec:module}--\ref{sec:determinant} construct the fixed-rank covers, and Sections~\ref{sec:genus-moves} and~\ref{sec:sharpness} compute their genera, moves and crossings and prove Theorem~\ref{thm:fixedrank}.

\section{Curves, covers and classes}\label{sec:prelim}

We collect the facts on covers of the line and on local differents used throughout, and define the notions attached to classes of correspondences.

\subsection{Models and Galois covers}\label{sec:models}
Curves are smooth, projective and geometrically integral unless stated otherwise. A finite separable extension of the function field of the projective line over a perfect field has a smooth projective model, obtained by normalizing the line in it. On either affine chart the integral closure is finite. Indeed, a field basis of integral elements exists by clearing denominators, and its trace-dual basis spans a module containing every integral element, since traces of integral elements lie in the integrally closed base ring. The trace pairing is nondegenerate by separability. Normal local rings at closed points are discrete valuation rings, and the resulting regular projective curves are smooth over the perfect ground field. Automorphisms over the line preserve the integral closures, and we identify field automorphisms with curve automorphisms by inverse pullback.

Let $k$ be algebraically closed and let $M$ be the splitting field over $k(x)$ of a separable polynomial. At a point of the line with local parameter $z$, choose a place of $M$ above it. Its completion is the splitting field over $k((z))$: the field generated there by the roots is finite over the complete base, hence complete, and contains the dense global field. Its automorphisms restrict to $M$ by permutation of the roots and preserve the place, and conversely the stabilizer of the place extends by continuity. The stabilizer is the inertia group, since the residue field is $k$. The Galois group acts transitively on the points over each point of the line. Otherwise, on the integral closure of an affine chart of the base, choose by the Chinese remainder theorem an element vanishing on one orbit and equal to one on another. Its product over the group is invariant and integral, hence belongs to the base chart, contradicting the two values. In particular the number of points in a fibre is the order of the group divided by the order of inertia.

We repeatedly use the following power series fact. If $z=z(\varpi)\in k[[\varpi]]$ has positive order $e$, then $1,\varpi,\ldots,\varpi^{e-1}$ form a $k((z))$-basis of $k((\varpi))$. Indeed, the orders of nonzero terms with these distinct powers are distinct modulo $e$. For spanning, cancel the leading term of a series of order $ej+i$, $0\le i<e$, with a scalar multiple of $z^j\varpi^i$, and iterate. The successive orders strictly increase, so the coefficients collected for each $i$ converge as Laurent series in $z$. Thus the local degree is the ramification index. We also use simple-root lifting. A simple residual root of a polynomial with integral coefficients lifts uniquely to a power series, since at each successive order the new coefficient has nonzero multiplier given by the residual derivative. Two lifts of the same simple root, even in an extension, agree, because their divided difference is a unit.

\subsection{Differents and the genus formula}\label{sec:differents}
For a finite separable map of curves over $k$, with local parameters $z$ downstairs and $\varpi$ upstairs and ramification index $e=\ord_\varpi z$, pullback of differentials gives
\[
 \ord_\varpi(a(z)\,dz)=e\ord_z a+\ord_\varpi(dz/d\varpi),
\]
since the pullback is $a(z(\varpi))z'(\varpi)\,d\varpi$. The last order $\mathfrak d$ is the different exponent, since the map on regular differentials in these bases is multiplication by $z'(\varpi)$, with cokernel of length $\mathfrak d$ \cite[\S1, (1.2) and the following paragraph]{BKW}. If $p\nmid e$, the leading term differentiates to order $e-1$, so $\mathfrak d=e-1$. For a tower the chain rule gives $\mathfrak d_{\rm total}=e_{\rm upper}\mathfrak d_{\rm lower}+\mathfrak d_{\rm upper}$.

A nonzero rational differential on a curve $X'$ over $k$ has divisor of degree $2g(X')-2$. Indeed, Riemann--Roch \cite[IV, Theorem~1.3]{H}, $\dim H^0(D)-\dim H^0(K_{X'}-D)=\deg D+1-g(X')$, applied at $D=0$ and $D=K_{X'}$ with $\dim H^0(0)=1$ gives $\dim H^0(K_{X'})=g(X')$ and then the degree. Pullback of a nonzero differential remains nonzero by separability. In a Galois cover $X\to X'$ the points over a given point of $X'$ have the same $e$ and $\mathfrak d$ by transitivity. Summing the order identity over a fibre therefore gives the Hurwitz formula \cite[Theorem~3.4.13]{St}
\begin{equation}\label{eq:hurwitz}
 \frac{2g(X)-2}{\deg(X/X')}=2g(X')-2+\sum_{x_0}\frac{\mathfrak d_{x_0}}{e_{x_0}},
\end{equation}
the sum running over the branch values $x_0$.

Now let $\cM/\cL$ be a finite totally ramified Galois extension of complete discretely valued fields with algebraically closed residue field (Galois for the statements on ramification groups), with group $I$, lower ramification groups $I_i$ and upper groups $I^v$. We write $\dbar_{\cM/\cL}\coloneqq\mathfrak d_{\cM/\cL}/e_{\cM/\cL}$ for the normalized different, also denoted $\dbar(I)$. We use from Serre \cite{Serre} Hilbert's formula $\mathfrak d_{\cM/\cL}=\sum_{i\ge0}(|I_i|-1)$ (Ch.~IV, \S1, Prop.~4), the passage of upper groups to quotients (Ch.~IV, \S3, Prop.~14) and the tower rule (Ch.~III, \S4, Prop.~8), which for $\cK\subset\cL\subset\cM$ reads
\[
 \dbar_{\cM/\cK}=\dbar_{\cL/\cK}+\dbar_{\cM/\cL}/e_{\cL/\cK}.
\]
With the change of variable $dv=|I_w|\,dw/|I_0|$ for $w>0$, Hilbert's formula becomes
\begin{equation}\label{eq:upper-different}
 \dbar(I)=1-|I|^{-1}+\int_0^\infty\bigl(1-|I^v|^{-1}\bigr)\,dv.
\end{equation}

\subsection{Classes of correspondences}\label{sec:classes}
Let $X$ be a curve of genus $g$. A \emph{move} on $X$ is a geometrically integral curve in $X\times X$, other than the diagonal, whose normalization has two finite separable projections to $X$. A \emph{system} is a curve with a finite set of moves that is symmetric, that is, closed under transposition, without repetitions. Its \emph{valency} $d$ is the sum of the first projection degrees, $R$ is the sum of the degrees of the differents of \emph{both} projections of all moves, and
\[
 \cN\coloneqq2+2g+R.
\]
Over any algebraically closed extension of the constants a \emph{class} is the set of endpoints of finite paths of moves starting at a given point, the empty path included. We write $n$ for the size of the geometric generic class. A system has \emph{descent parameter} $a$ if the curve and the set of moves descend to $K^\perf$ for a field $K$ of degree at most $a$ over a purely transcendental extension of $\F_p$ in finitely many variables, zero variables allowed. For \emph{transports}, equip $X$ with a line bundle of positive degree and each normalized move with an isomorphism from the first pullback of its dual to the second, inverted on reversal. A transported class starts with a nonzero dual vector at a point and records both the endpoint and the transported vector.

Suppose that the classes are finite and that $X\to X'$ is a separable map whose geometric fibres are the classes, a \emph{class map}. Let $\widetilde X$ be its smooth Galois closure, with geometric Galois group $\widetilde G$. Then $\widetilde G$ acts faithfully on the embeddings of $k(X)$ into $k(\widetilde X)$ over $k(X')$, equivalently on the geometric generic fibre. The \emph{original graph} has these embeddings as vertices, two of them joined when the pair lies on a move. In general the number of vertices is the index of a stabilizer, not necessarily the order of $\widetilde G$. The \emph{marked arithmetic lifts} are the semilinear lifts of coefficient automorphisms over $K$ that fix the embedding given by the inclusion. Each of them permutes the embeddings. For a partition of the vertices into the orbits of a normal subgroup of $\widetilde G$ that is invariant under the marked lifts, let $L$ be the kernel of the action of $\widetilde G$ on the parts. The \emph{normalized genus} of the faithful quotient graph is
\[
 \frac{2g(\widetilde X/L)-2}{|\widetilde G/L|}.
\]
The original graph is the partition into singletons, with $L=1$.

For an integer threshold $b\ge1$ smaller than the number of vertices, descend a normal series from $\widetilde G$ to $1$, maximal under refinement by normal subgroups of $\widetilde G$ invariant under the marked lifts. Stop at the first term with more than $b$ orbits on the vertices and pass to the faithful action on these orbits. This passage is the \emph{crossing}, and its \emph{distinguished factor} is the image of the preceding term. If the kernel on the orbits is $L$, we write $W=\widetilde X/L$ and $J'=\widetilde G/L$, so that the normalized genus at the crossing is $(2g(W)-2)/|J'|$.

\section{Local splitting fields}\label{sec:local}

We determine the local splitting fields of the covers of Theorem~\ref{thm:splitting} at zero and infinity.

Fix $s$ and $m\ge4$, and let $Q,N,\Phi$ be as in Theorem~\ref{thm:splitting}. Let $E$ be the splitting field of $\Phi(Z)-x$ over $\F_s(x)$ and $k=\overline{\F}_s$. In a common algebraic closure the roots of
\[
 Z(\Phi(Z)-x)=Z^{sQ}-Z^Q-xZ
\]
form an $\F_s$-vector space $V$, because all three exponents are powers of $s$ and the derivative is $-x\ne0$. There are $s^m$ roots, so $\dim V=m$. The nonzero roots generate both $E$ over $\F_s(x)$ and $kE$ over $k(x)$. Restriction and the action on roots therefore give injections
\begin{equation}\label{eq:galois-injections}
 \Gal(kE/k(x))\ \hookrightarrow\
 \Gal(E/\F_s(x))\ \hookrightarrow\ \GL(V).
\end{equation}
By \S\ref{sec:models}, the completion of $kE$ at a place over a point with parameter $z$ is the splitting field over $k((z))$, and its Galois group is the inertia group.

\begin{lemma}\label{lem:local-splitting}
For $s,m,\Phi,V,k$ as above, the geometric splitting field branches exactly at $0$ and $\infty$. At infinity inertia is cyclic of order $N$ and acts regularly on $V\setminus\{0\}$. At zero, put $\cK=k((x))$. For a root $\alpha$ reducing to $1$ and $\varpi_0^{Q-1}=x$, the splitting field is $\cK(\alpha,\varpi_0)$, with successive degrees $Q$ and $Q-1$, the latter tame. The kernel $V_0$ of reduction on $V$ is a hyperplane, and $\cK(V_0)=\cK(\varpi_0)$.
\end{lemma}

\begin{proof}
Factorization and differentiation give
\begin{equation}\label{eq:factorization}
 \Phi(Z)=Z^{Q-1}(Z^{s-1}-1)^Q,\qquad
 \Phi'(Z)=-Z^{Q-2}(Z^{s-1}-1)^Q.
\end{equation}
Every finite nonzero value therefore has $N$ simple preimages, which lift over the completion of the base itself. At infinity write $\varpi=1/\alpha'$ for a root $\alpha'$ and $z=1/x$. Then
\[
 z=\frac{\varpi^N}{1-\varpi^{N-Q+1}}.
\]
By the basis fact of \S\ref{sec:models}, the root field $k((\varpi))$ has degree $N$ over $k((z))$. Since $p\nmid N$, the unit multiplying $\varpi^N$ has an $N$th root with constant term one. Absorbing it into $\varpi$ gives a parameter $\varpi'$ with $\varpi'^N=z$. The field is cyclic Galois via $\varpi'\mapsto \zeta_0\varpi'$ for $\zeta_0\in\mu_N(k)$. The root $\alpha'$ generates it, so its $N$ conjugates exhaust the roots of $\Phi(Z)-x$ and the action is regular.

At zero all roots are integral by monicity, and by \eqref{eq:factorization} their residues lie in $\F_s$. Normalize $v(x)=1$. Every nonzero root reducing to zero has valuation $1/(Q-1)$. Substitute $Z=\varpi_0Z_0$ in $\Phi(Z)-x$ and divide by $x$. The reduction is $-Z_0^{Q-1}-1$, with $Q-1$ simple unit roots. All of them lift in $k[[\varpi_0]]$, and uniqueness accounts for every root of positive valuation. Together with zero these roots constitute $V_0$, of size $Q$. Each nonzero such root generates $\cK(\varpi_0)$, because its powers up to degree $Q-2$ have distinct valuations modulo $\mathbb Z$, while $[\cK(\varpi_0):\cK]=Q-1$.

Set $\alpha=1+y$ and embed $\cK$ in $k((y))$ by $x=\Phi(1+y)$. Since $(1+y)^{s-1}-1$ has order one, $x$ has order $Q$. Thus $\cK(\alpha)=k((y))$ has degree $Q$ over $\cK$. In a common local algebraic closure we now have $V=\F_s\alpha\oplus V_0$, since the sum consists of roots by linearity, is direct by reduction, and has size $sQ$. Consequently the splitting field is exactly $\cK(\alpha,\varpi_0)$. As $v_y(\varpi_0)=Q/(Q-1)$ in lowest terms, the same distinct-valuation argument gives degree at least $Q-1$ over $\cK(\alpha)$, and the defining equation gives equality. The extension is tame. Indeed $\varpi_1=\varpi_0/y$ satisfies $\varpi_1^{Q-1}=y\,\Phi(1+y)/y^Q$, of $y$-order one, so $\varpi_1$ is a uniformizer of this last field. Any other root reducing to $1$ differs from $\alpha$ by an element of $V_0$, and it is a conjugate of $\alpha$ since the $Q$ conjugates all reduce to $1$. Both computed inertia orders exceed one.
\end{proof}

\section{The groups and descent}\label{sec:groups}

We identify the geometric groups and show that every deck transformation is defined over $\F_s$. For $i\ne j$ and $\gamma$ in a field, let $E_{ij}$ be the matrix unit and $X_{ij}(\gamma)=1+\gamma E_{ij}$ the elementary matrix.

\begin{lemma}\label{lem:groups}
Under the assumptions of Lemma~\ref{lem:local-splitting} both inclusions in \eqref{eq:galois-injections} are equalities. The inertia at zero acts trivially on $V/V_0$, and the inertia at infinity contains the scalars $\F_s^\times$. Both $Y$ and $\Ybar$ have the integrality, constants and deck groups of Theorem~\ref{thm:splitting}.
\end{lemma}

\begin{proof}
Reduction identifies $V/V_0$ with $\F_s$, and inertia fixes the residue field. The subgroup fixing $\cK(\varpi_0)$ has order $Q$ and fixes $V_0$ pointwise. It is therefore the whole shear group
\[
 U_{V_0}=\{1+\eta:\eta\in\End(V),\ \eta(V)\subset V_0,\ \eta(V_0)=0\},
\]
since $\Hom_{\F_s}(V/V_0,V_0)$ has $Q$ elements. This normal $p$-subgroup of inertia has prime-to-$p$ quotient of order $Q-1$.

Let $\sigma_\infty$ generate the inertia at infinity. For every nonidentity power $\sigma_\infty^j$ the operator $\sigma_\infty^j-1$ is invertible by regularity. Hence $\sigma_\infty^j$ also fixes no nonzero covector, by transposition and inversion. There are $N$ nonzero covectors, so $\langle\sigma_\infty\rangle$ is regular on them and transitive on their kernels. The geometric group thus contains $U_{V'}$ for every hyperplane $V'$, by conjugation. Taking $V'$ to be the kernel of the $j$th coordinate gives every $X_{ij}(\gamma)$ with $i\ne j$ and $\gamma\in\F_s$.

These matrices generate $\SL(V)$, and the following argument works over every field. Row additions reduce any invertible matrix to a diagonal one. For a zero pivot add a lower row that is nonzero in the pivot column, which exists by invertibility of the remaining block, then clear below and finally above the pivots. In two coordinates, for $\gamma\ne0$,
\[
 w(\gamma)=X_{12}(\gamma)X_{21}(-\gamma^{-1})X_{12}(\gamma)
 =\begin{pmatrix}0&\gamma\\-\gamma^{-1}&0\end{pmatrix},\qquad
 w(\gamma)w(-1)=\diag(\gamma,\gamma^{-1}).
\]
Applying these products on the pairs $(i,m)$ produces any diagonal matrix of determinant one.

The cyclic action of $\sigma_\infty$ is irreducible, since an invariant subspace containing a nonzero vector contains its whole orbit. Thus the module over $\F_s[Z]$ with $Z$ acting by $\sigma_\infty$ is generated by any nonzero vector, and its annihilator is a maximal ideal generated by an irreducible polynomial of degree $m$. Identifying the quotient field with $\F_{s^m}$ makes $\sigma_\infty$ multiplication by some $\beta$ of order $N$. All nonzero field multiplications occur, in particular the scalars $\F_s^\times$. The characteristic polynomial of $\sigma_\infty$ is its minimal polynomial of degree $m$, so
\[
 \det\sigma_\infty=\prod_{i=0}^{m-1}\beta^{s^i}=\beta^{N/(s-1)}
\]
has order $s-1$. Together with $\SL(V)$ this proves the geometric equality, and \eqref{eq:galois-injections} proves the arithmetic one.

In particular $[kE:k(x)]=[E:\F_s(x)]=|G|$. A basis of $E$ over $\F_s(x)$ still spans $kE$ over $k(x)$ and hence remains independent. It follows that $E\otimes_{\F_s}k\to kE$ is injective, as one sees by expanding in the basis and using $\F_s(x)\otimes_{\F_s}k\hookrightarrow k(x)$, a localization. Every base-changed affine chart therefore has integral coordinate ring, and nonempty charts continue to intersect. This proves geometric integrality. A larger finite constant subfield would tensor with $k$ to a product of more than one copy of $k$ inside this domain, which is impossible. All arithmetic deck maps extend by the identity on $k$, and their number exhausts the geometric deck group.

The field $E^{\F_s^\times}$ has the same tensor injectivity by inclusion, so its smooth projective model $\Ybar$ is geometrically integral with full constants as well. Its degree over the line is $|G|/(s-1)$ by the same basis independence. Since $\F_s^\times$ is normal, $G/\F_s^\times$ acts faithfully over the line on $E^{\F_s^\times}$ and after constant extension, exhausting the deck groups in both cases. In particular $k(E^{\F_s^\times})=(kE)^{\F_s^\times}$ by degrees. This proves the assertions about the quotient.
\end{proof}

\section{The two genera and the full automorphism group}\label{sec:genera}

The local calculations give exact genera for both curves. We then use the projective quotient to obtain the lower bound for the full rational automorphism group.

\begin{lemma}\label{lem:genera}
In the geometric splitting cover of Lemma~\ref{lem:local-splitting} the different exponents over zero and infinity are $Q^2-2$ and $N-1$, respectively. The genera of this cover and of its scalar quotient satisfy \eqref{eq:normalized-genera} and \eqref{eq:limits}.
\end{lemma}

\begin{proof}
For the step of degree $Q$ at zero, \eqref{eq:factorization} gives
\[
 \ord_y(dx/dy)=\ord_y\Phi'(1+y)=Q.
\]
The next step has tame index $Q-1$, so the tower rule of \S\ref{sec:differents} gives $\mathfrak d_0=(Q-1)Q+Q-2=Q^2-2$. At infinity the extension is tame of degree $N$, so $\mathfrak d_\infty=N-1$. The formula \eqref{eq:hurwitz} for $Y\to\PP^1_x$ gives
\[
 \delta_Y=-2+\frac{Q^2-2}{Q(Q-1)}+\frac{N-1}{N}
 =\frac{Q-2}{Q(Q-1)}-\frac1N.
\]

For $Y\to\Ybar$ the stabilizers are the intersections of inertia with $\F_s^\times$. At zero a scalar acting trivially on the one-dimensional quotient $V/V_0$ is the identity. At infinity the whole of $\F_s^\times$ lies in inertia. These assertions hold at every point above the respective values by centrality. Thus the tame map $Y\to\Ybar$ of degree $s-1$ has different exponent $s-2$ at each of the $|G|/N$ points over infinity and different zero elsewhere, also when $s=2$. Consequently
\[
 2g_Y-2=(s-1)(2g_{\Ybar}-2)+\frac{|G|}{N}(s-2),\qquad
 \delta_{\Ybar}=\delta_Y-\frac{s-2}{N},
\]
as asserted. Over the common denominator $Q(Q-1)N$ the numerators of $\delta_Y$ and $\delta_{\Ybar}$ are $(s-1)Q^2-2sQ+2$ and $Q^2-(s+2)Q+2$. The second is positive since $Q\ge s^3>s+2$, and the first is at least the second.

Counting ordered bases gives $|G|=\prod_{i=0}^{m-1}(s^m-s^i)$, the formula of Theorem~\ref{thm:splitting}. The product $\prod_{i=1}^m(1-s^{-i})$ tends to a positive limit, since $-\log(1-z)\le2z$ for $0\le z\le1/2$ and $\sum_i s^{-i}<\infty$. By \eqref{eq:normalized-genera},
\[
 s^m\delta_Y\to s-1,\qquad s^m\delta_{\Ybar}\to1.
\]
Thus $g_Y$ and $g_{\Ybar}$ are both of order $s^{m^2-m}$ at fixed $s$, and $|G|/g_Y\sim 2s^m/(s-1)$, $|J|/g_{\Ybar}\sim2s^m$. For $g'=g_Y$ or $g_{\Ybar}$,
\[
 \log_s g'=m^2-m+O_s(1),\qquad
 \sqrt{\log_s g'}=m-\tfrac12+O_s(m^{-1}),
\]
the second estimate following by subtracting $(m-1/2)^2$ and dividing by the sum of the square roots. This gives both constants in \eqref{eq:limits}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:splitting}]
Lemma~\ref{lem:local-splitting} identifies the local splitting fields. By Lemma~\ref{lem:groups} the geometric and arithmetic groups coincide, so the splitting field has full constants and every deck transformation is rational. The same holds after passing to the quotient by the scalars. The two genus formulas and their limiting constants follow from Lemma~\ref{lem:genera}.
\end{proof}

For example, at $s=2$ and $m=4$ the scalar quotient is trivial, $|G|=20160$ and $g_Y=g_{\Ybar}=409$. At $s=3$ and $m=4$ the two genera are different, with $|G|=24261120$, $g_Y=280369$ and $g_{\Ybar}=64369$.

\begin{proof}[Proof of Theorem~\ref{thm:automorphisms}]
We recall why the rational automorphism group is finite for a curve $X$ of genus $g\ge2$ over $\F_s$. Field automorphisms act on the smooth projective model, since a birational self-map extends at each point by properness applied to the local discrete valuation ring, and the same holds for its inverse. The action on the sections of the third tensor power of the canonical bundle is faithful. Indeed, over $k$ the divisor $3K_X$ has degree $6g-6$, and subtracting up to two points still leaves degree greater than $2g-2$. Riemann--Roch therefore gives a drop of one in the dimension of sections at each subtraction, since a divisor of negative degree has no nonzero section. Thus the sections separate distinct geometric points. Sections commute with this extension of the field (tensor the equalizer for a finite affine cover with $k$), so an automorphism trivial on the rational section space fixes all geometric points and is the identity. The rational section space is finite-dimensional over a finite field.

Now take $F=\F_s(\Ybar_m)$. Lemma~\ref{lem:groups} gives $A_s(F)\ge |J|$ with $g_F=g_{\Ybar}$, so \eqref{eq:limits} gives \eqref{eq:limsup}. Moreover
\[
 \log\left(\frac{s^{\sqrt{\log_s g_{\Ybar}}}}{(\log g_{\Ybar})^\kappa}\right)
 =\sqrt{\log s\,\log g_{\Ybar}}-\kappa\log\log g_{\Ybar}\longrightarrow\infty.
\]
This proves \eqref{eq:polylog} on the same sequence. Taking $\kappa=0$ rules out every constant $C_s$ in \cite[Conjecture~7.1]{SXX}, even for a single prescribed $s$.
\end{proof}

The deck groups $G$ and $J$ are compatible with the linear bounds for solvable, $p$- and $p$-solvable rational subgroups in \cite[Theorems~4.6, 4.10 and~6.5]{SXX}, because neither satisfies those hypotheses. In both groups the image of $\SL_m(s)$ is nontrivial, since a nonidentity transvection is not scalar, and it is generated by elements of order $p$. It is perfect. With $[y,y']=yy'y^{-1}y'^{-1}$ and distinct indices $i,j,l$, multiplication of matrix units gives
\begin{equation}\label{eq:commutator}
 [X_{ij}(\gamma),X_{jl}(\gamma')]=X_{il}(\gamma\gamma'),
\end{equation}
since $E_{ij}E_{jl}=E_{il}$ while the reverse product and all further products with $E_{il}$ vanish. Thus every elementary generator is a commutator. This image has no nontrivial prime-to-$p$ quotient by generation, and no nontrivial $p$-group quotient by perfectness. Indeed, a nontrivial finite $p$-group has a quotient of order $p$, by induction modulo a central subgroup of order $p$, which exists because the class equation gives a nontrivial center. A series with successive factors $p$-groups or prime-to-$p$ groups would give such a first nontrivial quotient. Intersecting a series with a subgroup preserves these conditions on factors, and solvable groups admit such series by refinement into cyclic factors of prime order. Hence neither deck group is solvable, a $p$-group or $p$-solvable.

\subsection{The different in a wild tower}\label{sec:tower}
The binary splitting curve in dimension six shows the role of the ramification index in the tower formula. Here $s=2$, $m=6$, $Q=32$ and $\Phi=Z^{63}-Z^{31}$. At zero the intermediate field defined by $x=\Phi(1+y)$ has degree $32$ and different exponent $32$, since $\Phi'(1+y)=(1+y)^{30}y^{32}$. The next degree $31$ is tame, so the normalized contribution of zero is
\[
 1+\frac{30}{32\cdot31}=\frac{511}{496}.
\]
Infinity contributes $62/63$, and the normalized genus is $449/31248$, strictly between zero and $1/42$.

The shears along the reduction hyperplane in Lemma~\ref{lem:groups} form the wild inertia group $P\cong(\mathbb Z/2\mathbb Z)^5$. The tame action on their increments is faithful because these increments generate the tame field, so the effective tame degree is $e_0=31$. Removing the bottom tame contribution gives $\dbar(P)=2(1-1/32)$. The first two lower groups account for this entire value, so $P_2=1$. For any subgroup $P'$ of index two, the lower filtration is obtained by intersection. Its last upper jump is $\nu=1$, with $|P'^1|=16$, $\dbar(P')=2(1-1/16)$ and $\dbar(P/P')=1$. No invariance of $P'$ under the tame action is needed.

In general, for $e=[P:P']$ the contribution above the tame extension is $(\dbar(P/P')+\dbar(P')/e)/e_0$. Substituting \eqref{eq:upper-different} for $\dbar(P')$, with $P'^v=P'^i$ for $i-1<v\le i\le\nu$ and $P'^v=1$ for $v>\nu$, gives the branch term
\begin{equation}\label{eq:tower}
 1-\frac1{e_0|P|}+\frac{e\,\dbar(P/P')-e+1+\nu}{e\,e_0}-
 \sum_{i=1}^\nu\frac1{e\,e_0|P'^i|}.
\end{equation}
Replacing $\nu/(e\,e_0)$ by $\nu/e_0$ while retaining the same subtractions adds $1/62$ and gives the incorrect value $519/496$. Thus formal upper terms of this shape need not be actual branch contributions.

\section{Finite classes with three symmetric moves}\label{sec:three-moves}

We realize the fibres of the two covers of Theorem~\ref{thm:splitting} as classes generated by boundedly many automorphisms and their inverses, in the sense of \S\ref{sec:classes}.

\begin{theorem}\label{thm:three-moves}
For either cover $\pi:X\to\PP^1_x$ of Theorem~\ref{thm:splitting}, let $n$ be the order of its deck group and $g=g(X)$. There are symmetric moves defined over $\F_s$ with $R=0$, of valency at most four in all cases and at most three if $p=2$ or $m\ge5$. Every geometric class is the entire geometric fibre of $\pi$ as a set. In particular all classes have at most $n$ points, with equality off the two branch fibres. There are dual-line transports for which the projection of each transported class to the ordinary class is bijective, including over branch values. The normalized genus of the original class graph is $(2g-2)/n$.
\end{theorem}

\begin{lemma}\label{lem:generators-gl}
For a power $s$ of $p$ and $m\ge4$, fix a generator $\xi$ of $\F_s^\times$ and let $\zeta=(-1)^{m-1}\xi$. In a basis $e_1,\ldots,e_m$ set
\[
 \Omega e_i=e_{i+1}\ (i<m),\qquad \Omega e_m=\zeta e_1.
\]
Then $\Omega$ and $X_{12}(1)$ generate $\GL_m(s)$. If $p$ is odd and $m\ge5$, one can replace $X_{12}(1)$ by the involution $\iota=X_{12}(1)\diag(-1,1,-1,1,\ldots,1)$.
\end{lemma}

\begin{proof}
We have $\det\Omega=(-1)^{m-1}\zeta=\xi$. The conjugates $\Omega^jX_{12}(1)\Omega^{-j}$, $0\le j<m$, are $X_{i,i+1}(1)$ for $1\le i<m$ and $X_{m1}(\zeta^{-1})$, because in the last conjugation the second basis vector maps to $\zeta e_1$ while the first maps to $e_m$. Iterating \eqref{eq:commutator} along a simple directed path multiplies its edge coefficients. The path $3\to4\to\cdots\to m\to1\to2$ gives $X_{32}(\zeta^{-1})$. Given $X_{12}(\gamma)$, take commutators first with $X_{23}(1)$ and then with $X_{32}(\zeta^{-1})$ to obtain successively $X_{13}(\gamma)$ and $X_{12}(\gamma\zeta^{-1})$. Thus all powers of $\zeta^{-1}$ occur in position $(1,2)$. Products there add coefficients, so we obtain $\F_p[\zeta^{-1}]=\F_s$, since this finite subring is a field and contains $(-1)^{m-1}\zeta=\xi$. This step allows nonprime $s$. Conjugation now gives arbitrary coefficients on every edge of the cycle, and simple directed paths give every elementary matrix. The row reduction in the proof of Lemma~\ref{lem:groups} and the determinant of $\Omega$ finish the proof of generation.

For odd $p$ let $\Sigma_i$ be the diagonal matrix negating the coordinates $i$ and $i+2$, so that $\iota=X_{12}(1)\Sigma_1$. Since $\Sigma_1$ inverts $X_{12}(1)$ by conjugation, $\iota$ is an involution. For $m\ge5$ we have $\Omega^2\iota\Omega^{-2}=X_{34}(1)\Sigma_3$. The matrix $\Sigma_3$ commutes with $X_{12}(1)$ and $\Sigma_1$, while $X_{12}(1)$ commutes with $X_{34}(1)$ and $\Sigma_1$ inverts it. Hence
\[
 [\iota,\Omega^2\iota\Omega^{-2}]=X_{34}(-1)\Sigma_3\Sigma_3^{-1}X_{34}(-1)=X_{34}(-2).
\]
Raising to an integer power inverse to $-2$ modulo $p$ gives $X_{34}(1)$, and conjugating by $\Omega^{-2}$ recovers $X_{12}(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three-moves}]
Use the graphs of $\Omega$, $X_{12}(1)$ and their inverses, replacing $X_{12}(1)$ by $\iota$ in the odd case of Lemma~\ref{lem:generators-gl}, and use their images in $J$ on $\Ybar$. Delete identity maps and repetitions. In characteristic two $X_{12}(1)$ is itself an involution. Thus the symmetric set has the asserted valency, and each graph has two isomorphic projections, so $R=0$. The wild different in Lemma~\ref{lem:genera} belongs to the class map, not to the moves.

Paths give exactly the action of the deck group, which these elements generate. The action is transitive on each geometric fibre by \S\ref{sec:models}, also after extending the algebraically closed constants, because geometric integrality keeps the cover integral of degree $n$, with $n$ distinct deck maps. Away from $0$ and $\infty$ inertia is trivial, so the action there is free. More explicitly, the class sizes over $0$ and $\infty$ are $|G|/(Q(Q-1))$ and $|G|/N$ on $Y$, and $|J|/(Q(Q-1))$ and $|J|/(N/(s-1))$ on $\Ybar$, by the intersections with the scalars computed in the proof of Lemma~\ref{lem:genera}. No restriction to rational starting points is involved.

The class map is $\pi$. Its fibres are the classes, and the rational functions equalized by all moves are exactly the invariant field, generated by $x$. The cover is already Galois, so in the notation of \S\ref{sec:classes} we have $\widetilde X=X$, $\widetilde G$ is the deck group, and the action on the vertices of the original graph is regular. The partition into singletons is preserved by every marked lift, since each lift permutes the embeddings, and $L=1$. This gives the asserted normalized genus, with reciprocal $n/(2g-2)\sim n/(2g)$.

Finally take the line bundle $\pi^*\cO_{\PP^1}(1)$, of degree $n>0$. For the two projections $\mathrm{pr}_1,\mathrm{pr}_2$ of any graph we have $\pi\circ\mathrm{pr}_1=\pi\circ\mathrm{pr}_2$, so the two pullbacks of the dual bundle are canonically the same pullback of $\cO(-1)$. Starting over a point $x_0$ one retains the same nonzero element of $\cO(-1)_{x_0}$ along every path. All returns are the identity, even at special starts, and each reachable point carries exactly one reachable vector.
\end{proof}

\begin{corollary}\label{cor:classes}
Fix any prime $p$. Even with descent parameter $a=1$, valency $d=3$ and $R=0$, there is a sequence of systems for which the generic class size $n$ satisfies
\[
 \frac{n}{\cN(\log\cN)^\kappa}\longrightarrow\infty
 \quad(\kappa\ge0\text{ fixed}),\qquad
 \frac{2g-2}{n}\longrightarrow0.
\]
The statements hold for ordinary and transported classes. Over each fixed power $s$ of $p$ the linear family satisfies more precisely
\[
 \log_s(|G|/g_Y)=\sqrt{\log_s g_Y}+\log_s\!\left(\frac{2\sqrt{s}}{s-1}\right)+o(1),
\]
and the projective family has the analogous formula for $|J|/g_{\Ybar}$ with constant term $\log_s(2\sqrt{s})$.
\end{corollary}

\begin{proof}
The finite field $\F_s$ is perfect and gives $a=[\F_s:\F_p]$ in transcendence degree zero. Take $s=p$ and $m\ge5$ in Theorem~\ref{thm:three-moves} for $a=1$ and $d=3$. The formulas follow by taking logarithms in \eqref{eq:limits}. Since $\cN=2+2g\sim2g$, the comparison in the proof of Theorem~\ref{thm:automorphisms} gives the divergence. The decay is \eqref{eq:normalized-genera}. In particular there is no uniform positive lower bound for the normalized genus of these original graphs. Here $n=\cN^{1+o(1)}$, in accordance with the bound $n\ll_{p,a,d,\varepsilon}\cN^{1+\varepsilon}$ of \cite[Theorem~4.1]{companion-bounds}.
\end{proof}

One can also extend the prime-field examples to any fixed $\F_{p^j}$ while retaining their model with $a=1$. The geometric curve, the genus and the geometric deck group are unchanged, and geometric integrality implies full constants over the enlarged field by the tensor argument in the proof of Lemma~\ref{lem:groups}. In particular the linear deck group remains $\GL_m(p)$, not $\GL_m(p^j)$ for $j>1$. The scale in \eqref{eq:limsup} with base $s$ comes from constructing the family directly with that $s$.

\section{One module for all levels}\label{sec:module}

We now turn to the fixed-rank covers of Theorem~\ref{thm:fixedrank}. We choose the coefficients of a Drinfeld module to prescribe its reduction at finitely many places, and we compute its endomorphisms.

Let $p,r,r_0,q,f,J,S,K_0$ be as in Theorem~\ref{thm:fixedrank}. Write $A=\F_p[T]$ and $H=K_0(x)$, and put $t=T$ in case~\ref{item:generic} and $t=1$ in case~\ref{item:special}. Thus the structural map $A\to H$ sends $T$ to $t$. A rank $r$ Drinfeld module over $H$ is determined by
\[
 \phi_T(Z)=tZ+\sum_{j=1}^r a_j Z^{p^j},\qquad a_r\ne0,
\]
using composition for multiplication in $A$. A \emph{level} is a monic irreducible $\lambda\in A$ of degree $f$ with $\lambda(t)\ne0$, and the level $T$ is allowed in both cases. Then $\phi_\lambda$ has degree $p^{rf}$ and derivative $\lambda(t)$, so its roots constitute an $r$-dimensional vector space $\phi[\lambda]$ over $A/\lambda$ under the $A$-action. The \emph{projective torsion field} is the fixed field of the kernel of the resulting projective representation. At a geometric completion $\cK=k((z))$ of $H$ the residue field is algebraically closed and $\lambda(t)$ is a unit. \emph{Stable rank} $\rho$ means that in an integral model the reduction of $\phi_T$ has degree $p^\rho$ with $\rho\ge1$, and \emph{good reduction} means $\rho=r$.

\begin{lemma}\label{lem:module}
In either case one can choose a single $\phi/H$ of rank $r$ such that at all zeros of $h=x^{p^2}-x$ the reduction is $t(Z-Z^p)$ and wild inertia acts nonabelianly on $\phi[T]$. At a further irreducible $u\in\F_p[x]$ prime to $h$ one can arrange
\[
 \phi_T(Z)\equiv tZ+Z^{p^{r-1}}+u Z^{p^r}\pmod{u^2}.
\]
In case~\ref{item:special} impose in addition good reduction at $x=\infty$, with reduced $T$-action $\Pi(\tau)=1+\tau+\tau^{r-1}+\tau^r$, where $\tau(Z)=Z^p$ and $1$ is the identity operator.
\end{lemma}

\begin{proof}
Choose distinct positive integers $\nu_i$ prime to $p$ and different from $1$ and $p+1$, for $1\le i\le r-3$. In a separable closure take
\[
 \omega_1^p-\omega_1=h^{-1},\qquad \omega_2^p-\omega_2=h^{-(p+1)},\qquad \omega_3^p-\omega_3=h^{-1}\omega_2,
 \qquad \omega_{3+i}^p-\omega_{3+i}=h^{-\nu_i}.
\]
At each simple geometric zero of $h$, the first two right sides are independent modulo $\{w^p-w\}$, since every nonzero $\F_p$-combination has pole order prime to $p$, which is impossible for such a difference. The local group on $(\omega_1,\omega_2)$ is the full translation plane, since a proper subspace would fix a nonzero linear combination. The triple $(\omega_1,\omega_2,\omega_3)$ generates a normal extension, and every conjugate has the form
\[
 (\omega_1+\gamma_1,\ \omega_2+\gamma_2,\ \omega_3+\gamma_2\omega_1+\gamma_3),\qquad \gamma_1,\gamma_2,\gamma_3\in\F_p.
\]
Lifts of the two coordinate translations have commutator translating $\omega_3$ by $\pm1$. Thus the image is all of $U_3(\F_p)$, also when $p=2$. It acts faithfully on the span of $1,\omega_1,\omega_3$, since $\omega_2=h(\omega_3^p-\omega_3)$. Adjoining the $\omega_{3+i}$ still gives a $p$-extension, hence an image of wild inertia, because the residue field is algebraically closed and tame inertia is pro-prime-to-$p$.

With $v(h)=1$ the valuations of $\omega_1,\omega_3,\omega_{3+i}$ are $-1/p$, $-(2p+1)/p^2$ and $-\nu_i/p$, respectively, by the equations and $v(\omega_2)=-(p+1)/p$. They are distinct and negative. Consequently $\cV=\langle 1,\omega_1,\omega_3,\omega_{3+i}\rangle_{\F_p}$ has dimension $r$, and only its constant line is integral. The conjugacy formulas give global Galois stability. The polynomial
\[
 \phi^0_T(Z)=tZ\prod_{0\ne v\in \cV}(1-Z/v)
\]
therefore belongs to $H[Z]$. It is additive, because enlarging the root space of a monic subspace polynomial $\Psi$ by one independent vector $w$ replaces $\Psi$ by $\Psi^p-\Psi(w)^{p-1}\Psi$, starting with $Z$. At every indicated zero the nonconstant vectors give factors reducing to $1$, and the constant line gives the reduction $t(Z-Z^p)$.

Prescribe the higher coefficients of $\phi_T$ congruent to those of $\phi^0_T$ to sufficiently high precision at each \emph{closed} factor of $h$, and independently prescribe the jets at $u$ and, in case~\ref{item:special}, at infinity. One can take $u$ of degree three. For explicit simultaneous approximation, divide the desired polynomial numerators by a common denominator $w^{n_0}$ with $w$ irreducible away from $hu$, and impose the finite jets by the Chinese remainder theorem modulo the product of their moduli. In case~\ref{item:special} first take a constant multiple of $w^{n_0}$ giving the value at infinity, then add a remainder of degree less than that of this product, which is less than $n_0\deg w$, to fit the finite jets. These jets at closed places persist at every geometric factor, since the defining polynomials are separable.

In the finite local splitting field of $\phi^0_T$ each $v\in \cV$ then satisfies $v_\cK(\phi_T(v))>0$, for the valuation extended from $\cK$, by taking the precision larger than all possible losses from the finitely many powers of these roots. The equation for a correction $y$ is $\phi_T(y)=-\phi_T(v)$, with integral coefficients and unit derivative $t$. Simple-root lifting (\S\ref{sec:models}) gives exactly one $y$ of positive valuation. The balls are disjoint, since differences of distinct vectors have valuation $\le0$. The resulting bijection to the new roots is equivariant and additive by uniqueness and the ultrametric inequality. This proves all assertions.
\end{proof}

\begin{lemma}\label{lem:endomorphisms}
For either module of Lemma~\ref{lem:module}, $\End_{\bar H}(\phi)=\phi(A)$. In case~\ref{item:special} the module is non-isotrivial.
\end{lemma}

\begin{proof}
Extend a valuation at a zero of $h$ to $\bar H$. For a nonzero additive polynomial $\Xi$ commuting with $\phi_T$, let $\mu$ be the least valuation of its coefficients and write $\Xi=y\Xi_0$ with $v(y)=\mu$. If $\mu<0$, the Gauss valuation of $\Xi\circ\phi_T$ is at least $\mu$, whereas that of $\phi_T\circ\Xi$ is at most $p\mu$ since $a_1$ is a unit. Indeed, dividing $\phi_T(yZ)$ by a coefficient of minimum valuation gives a nonzero reduction, which remains nonzero upon composition with the nonconstant $\bar\Xi_0$. If $\mu>0$, division of the equality by $y$ and reduction give $\bar\Xi_0\circ\bar\phi_T=t\bar\Xi_0$, which is impossible by degrees. Hence $\mu=0$, and applying this to differences shows that reduction is injective on commuting polynomials.

For a reduced commuting polynomial of degree $p^j$, compare its leading coefficient with that of $\bar\phi_T^{\circ j}$. Both leading coefficients $\beta$ satisfy $\beta(-t)^{p^j}=(-t)\beta^p$, so their ratio lies in $\F_p^\times$. Subtraction and induction down to $j=0$ give exactly the reduced copy of $A$, and injectivity proves the claim. In case~\ref{item:special} the scaling invariant $a_1^{p^r-1}/a_r^{p-1}$ has a pole at $h=0$, so it cannot become a constant of a finite field under isomorphism, as the units of the additive composition ring have degree one.
\end{proof}

\section{The arithmetic image}\label{sec:image}

We determine the arithmetic image separately for the two choices of the constant field.

\begin{lemma}\label{lem:image}
In case~\ref{item:generic} the arithmetic image on $\phi[\lambda]$ is $\GL_r(q)$ for all but finitely many levels. In case~\ref{item:special} it contains $\SL_r(q)$ for all but finitely many levels, and for every sufficiently large degree one can choose a level giving $\GL_r(q)$.
\end{lemma}

\begin{proof}
In case~\ref{item:generic}, Pink and R\"utsche \cite[Theorem~0.1]{PR} (see also \cite[\S2, Theorem~2.5]{KP}) prove open adelic image for a Drinfeld module of generic characteristic over a finitely generated field with absolute endomorphism ring $A$. Here $A$ is regular away from infinity on the rational $T$-line, $H=\F_p(T)(x)$ is finitely generated, the structural map is injective and Lemma~\ref{lem:endomorphisms} applies. An open subgroup of $\prod_\lambda\GL_r(A_\lambda)$ contains the full product outside finitely many factors, with the identity at the excluded ones. Reduction gives the assertion.

In case~\ref{item:special} we use Pink's trace-field theorem \cite[Theorems~1.1--1.3(a)]{Pink} and the image theorem in special characteristic of Devic and Pink \cite[Theorems~1.1--1.2]{DP}, in the combined form of \cite[\S2, (2.4), Theorems~2.6, 2.8, 2.9 and~(2.7)]{KP}. We state the specialization of those results that we need. Consider a non-isotrivial Drinfeld module of special characteristic over a finitely generated field whose absolute endomorphism ring is the admissible coefficient ring $A$ itself, so that one may take $A'=A$, $\phi'=\phi$ and $K'=H$ in the notation of \cite{KP}. There is an admissible subring $A_0=A\cap E_0$, with $E_0=\Frac(A_0)\subset\Frac(A)$, whose \emph{fraction field} contains all adjoint Frobenius traces on a normal affine good model of finite type. For rank $\ne2$ these traces generate $E_0$. For a monic Frobenius polynomial $\sum_{i=0}^r c_i Z^i$ the adjoint trace is $c_1 c_{r-1}/c_0$. If $A_0=A$, the adelic image away from the characteristic ideal is commensurable with the product of the closed scalar group generated by a generator of a power of that ideal and $\prod_{\lambda\ne\mathfrak p_0}\SL_r(A_\lambda)$. Indeed, the endomorphisms on restriction to $A_0$ are then just $A$, already defined over $H$, so the local commutants in \cite[Theorem~2.9]{KP} are full matrix rings and the reduced norm is the determinant.

Here $H=\F_p(x)$, $\mathfrak p_0=(T-1)$, and Lemma~\ref{lem:endomorphisms} verifies the two hypotheses on the module. In the notation preceding \cite[(2.4)]{KP}, the maximal commutative subring is already $A$, integrally closed and defined over $H$, so the isogeny can be the identity. Remove from $\PP^1_x$ the poles of the coefficients and the zeros of $a_r$. The resulting affine open set contains infinity by Lemma~\ref{lem:module} and gives the required normal good model. At infinity the Frobenius polynomial is
\[
 \Pi(Z)-T=Z^r+Z^{r-1}+Z+1-T.
\]
Indeed, for $\lambda\ne T-1$ and $\mu\ge1$, reduction identifies the $\lambda^\mu$-torsion with that of $\Pi(\tau)$, by simple-root lifting (\S\ref{sec:models}). The latter is the kernel of $\lambda(\Pi(\tau))^\mu$. On this $\F_p$-space of dimension $rf\mu$ the operator $\tau$ has minimal polynomial $\lambda(\Pi(Z))^\mu$, because no polynomial of smaller degree can annihilate that many elements, by the root bound for additive polynomials. Thus the space is cyclic over $\F_p[Z]$ and isomorphic to
\[
 \F_p[Z]/(\lambda(\Pi(Z))^\mu)=(A/\lambda^\mu)[Z]/(\Pi(Z)-T),
\]
with $Z$ acting by Frobenius. The companion matrix in the power basis proves the formula at every precision. Inverting Frobenius would leave the adjoint trace unchanged. The trace $1/(1-T)$ generates $\F_p(T)$, forcing $A_0=A$. Commensurability now gives the assertion about $\SL_r$. The intersection with the displayed product with scalars is closed of finite index, hence open, and its intersection with the special linear product is open there. Elementary matrices lift under reduction.

Finally choose $\xi$ primitive in $\F_q^\times$ and let $\lambda$ be the minimal polynomial of $1+(-1)^{r+1}\xi$ over $\F_p$. Its degree is $f$ since $\xi$ generates the field. Frobenius at infinity has determinant $(-1)^r(1-T)\equiv\xi\pmod\lambda$. Thus at these levels the arithmetic image is full for $f$ large.
\end{proof}

\section{Local uniformization}\label{sec:uniformization}

We describe the local modules at places of bad reduction in a form that applies to both constructions.

\begin{lemma}\label{lem:uniformization}
At each geometric place there are a fixed finite separable extension $\cK'/\cK$ giving stable rank $\rho\ge1$, a good module $\psi$ of rank $\rho$ over $\cK'$ and a Galois-stable discrete free $A$-lattice $\Lambda\subset (\cK')^{\rm sep}$ of rank $r-\rho$ for the $\psi$-action, such that for every level
\begin{equation}\label{eq:uniformization}
 \phi[\lambda]\simeq\psi_\lambda^{-1}(\Lambda)/\Lambda,\qquad
 0\longrightarrow\psi[\lambda]\longrightarrow\phi[\lambda]
 \xrightarrow{\ \psi_\lambda\ }\Lambda/\lambda\Lambda\longrightarrow0
\end{equation}
equivariantly over $\cK'$, the arrow being applied to representatives. Nonzero periods have negative valuation. The good torsion is rational over $\cK'$ and distinct modulo the maximal ideal. At $h=0$ and $u=0$ one takes $\cK'=\cK$, with ranks $1$ and $r-1$, respectively.
\end{lemma}

\begin{proof}
Scaling to $y^{-1}\phi_T(yZ)$ with $v(y)=-\min_{j\ge1}v(a_j)/(p^j-1)$, omitting zero coefficients, gives stable reduction, and since the denominator divides some $p^j-1$, a tame extension suffices. At the prescribed places scaling is unnecessary. A good module has integral level polynomial with unit leading coefficient and unit derivative $\lambda(t)$, so simple-root lifting proves the assertion on torsion. For $\rho=r$ take $\Lambda=0$.

The uniformization used here is the case of a complete valuation ring of height one in \cite[\S2.3, Proposition~2.3.1, conventions~2.3.3, Lemma~2.3.4 and Proposition~2.3.5(1), including its proof on p.~15]{FKS}. Indeed, the stable polynomial defines a generalized Drinfeld module with trivial line bundle over the complete discrete valuation ring, of generic rank $r$ and residual rank $\rho$, and every level in question has unit structural image. The ring need only be an $A$-algebra, and the residue field need not be finite. We include a direct proof for this polynomial ring to make the uniformity in the level explicit, also in special characteristic and for $p=2,3$.

Write $\phi^{\rm st}_T$ for $\phi_T$ in stable coordinates, and $\cO,\mathfrak m$ for the valuation ring and maximal ideal of $\cK'$. We construct a good $\psi_T=t+\sum_{j=1}^\rho b_j\tau^j$ with $b_\rho$ a unit and $\psi_T\equiv \phi^{\rm st}_T\bmod\mathfrak m$, and an additive series $\Theta=1+\sum_{i\ge1}\Theta_i\tau^i$ with $\Theta_i\in\mathfrak m$ tending to zero, solving $\phi^{\rm st}_T\Theta=\Theta\psi_T$. Start modulo $\mathfrak m$ with $\Theta=1$ and truncate $\phi^{\rm st}_T$ at $\rho$ for $\psi_T$. At precision $\mathfrak m^j$, $j\ge1$, corrections $\Theta',\psi'$ to $\Theta,\psi_T$ with coefficients in $\mathfrak m^j$, no linear term and $\deg_\tau\psi'\le\rho$ change the error modulo $\mathfrak m^{j+1}$ by
\[
 t\Theta'-\Theta'\psi_T-\psi',
\]
because positive Frobenius powers of correction coefficients vanish at this precision. The error is polynomial at each stage and has no linear term. Cancel its highest term, of index $i>\rho$, by choosing $\Theta'_{i-\rho}$, whose multiplier $-b_\rho^{p^{i-\rho}}$ is a unit. Descend until $\psi'$ can cancel everything left. The limits give the asserted equation, and $\Theta_i\to0$ since the approximants are polynomials at each precision.

In fact $\Theta$ converges on every bounded ball. Normalize the valuation on $\cK'$ to have value group $\mathbb Z$, put $\mu_i=v(\Theta_i)$ for $i\ge1$ (allowing $+\infty$), and $\eta=r/(r-\rho)>1$. For some $C_0>0$ we have $\mu_i\ge C_0 p^{\eta i}$ for $1\le i\le r$. Suppose $i_0>r$ is the first index where this fails, and choose $i_1\ge i_0$ to be the \emph{last} minimum of $\mu_i$ for $i\ge i_0$. In degree $i_1+\rho$ of $\Theta\psi_T$ the unique term of least valuation is $\Theta_{i_1}b_\rho^{p^{i_1}}$, of valuation $\mu_{i_1}$. In $\phi^{\rm st}_T\Theta$ the terms indexed by $j\le\rho$ have strictly larger valuation, since either the index $i_1+\rho-j$ exceeds $i_1$ or the term is the $p^\rho$ power at $i_1$. For $j>\rho$ put $i=i_1+\rho-j>0$. If $i\ge i_0$, then $p^j\mu_i>\mu_{i_1}$. Otherwise
\[
 p^j\mu_i\ge C_0 p^{\eta i_1+j-\eta(j-\rho)}\ge C_0 p^{\eta i_1}>\mu_{i_1},
\]
since $j\le r$. This contradicts the equation and proves convergence everywhere.

The map $\Theta$ is bijective on the integral ball of each finite extension, because its nonlinear part is strictly contracting there, with Lipschitz constant at most $|\varpi|$ for a uniformizer $\varpi$ of $\cK'$. It is onto $(\cK')^{\rm sep}$. For $y\ne0$ take a polynomial truncation $\Theta^{[\ell]}$. Some root $z$ of $\Theta^{[\ell]}(Z)-y$ has $|z|\le |y|$, since otherwise the sum of the reciprocal roots would have absolute value $<1/|y|$, contrary to the linear and constant coefficients. The roots are separable, and for $\ell$ large the tail on this ball is integral. Correct $z$ by an integral element in a finite complete extension, using additivity and the bijection on the integral ball. The kernel $\Lambda$ meets bounded balls in finite sets. Indeed, on a fixed ball take a truncation whose tail is integral there. For each kernel point $z$ the value $\Theta^{[\ell]}(z)$ is integral, and we subtract from $z$ the unique integral preimage of this value under $\Theta^{[\ell]}$. The resulting root of the truncation determines $z$ uniquely, since two such $z$ differing by an integral element coincide. In particular every nonzero period has negative valuation.

The kernel is Galois stable and $\psi$-stable by the equation. On nonzero periods, $|\psi_\beta(z)|=|z|^{p^{\rho\deg\beta}}$ for $0\ne\beta\in A$ by good reduction, so the kernel is torsion-free. Surjectivity of $\Theta$ and of the separable $\psi_\lambda$ gives \eqref{eq:uniformization} by taking preimages, and $\psi[\lambda]\cap\Lambda=0$. At $\lambda=T$ this gives $|\Lambda/T\Lambda|=p^{r-\rho}$. Choose finitely many representatives of norm at most $B\ge1$. Every period of norm $>B$ is a representative plus $\psi_T$ of a period of strictly smaller norm, and this descent terminates by finiteness in bounded balls. Thus $\Lambda$ is finitely generated, hence free over the principal ideal domain $A$, of rank $r-\rho$.
\end{proof}

\section{Large wild groups and bounded normalized different}\label{sec:wild}

We compare the growth of wild inertia with its contribution to the genus.

At each bad geometric place fix a finite Galois extension $\cL/\cK$ containing $\cK'$ and a basis $\theta_1,\ldots,\theta_{r-\rho}$ of $\Lambda$, independently of the level. Write $G_\cK$ and $G_\cL$ for the absolute Galois groups of $\cK$ and $\cL$ and normalize $v_\cL(\cL^\times)=\mathbb Z$. Over $\cL$ the action in \eqref{eq:uniformization} fixes the subspace and the quotient elementwise, hence factors through a subgroup of the additive group
\[
 \Hom_{A/\lambda}(\Lambda/\lambda\Lambda,\psi[\lambda]).
\]
It is supplied by wild inertia: the tame quotient has no nontrivial finite $p$-quotient, and wild inertia of $\cL$ maps into wild inertia of $\cK$ since it is pro-$p$ and the residue fields are algebraically closed.

\begin{lemma}\label{lem:wild}
At each zero of $h$, for every sufficiently large level the projective wild image is nonabelian and has order $\gg q$.
\end{lemma}

\begin{proof}
Here $\cK'=\cK$ and $\rho=1$. Some wild $\sigma\in G_\cK$ acts nontrivially on $\Lambda$, since otherwise the action at level $T$ would already be by commuting translations, contrary to Lemma~\ref{lem:module}. Fix $\theta\in\Lambda$ with $\eta=(\sigma-1)\theta\ne0$ and put $\mu=-v_\cL(\eta)>0$. A solution of $\psi_\lambda(z)=\eta$ has valuation $-\mu/q$, because it must be negative and then the leading term of degree $q$ uniquely dominates. For $q>\mu$ this is nonintegral. The orbit of $z$ over $\cL$ has size at least $q/\gcd(q,\mu)$ by the ramification index. Its displacements lie in $\psi[\lambda]$ and cannot be nonzero periods. Thus the translation image has at least this size, and by \eqref{eq:uniformization} it contains a wild translation $\nu_0$ with $\nu_0(\bar\eta)\ne0$. Conjugation by $\sigma$ takes $\nu_0$ to $\nu_0\circ\sigma^{-1}$, because the good subspace is fixed over $\cK$. This differs from $\nu_0$ since $\nu_0((\sigma-1)\bar\theta)\ne0$. Projectivization is injective on the wild image, a $p$-group, since the scalar kernel has order $q-1$.
\end{proof}

\begin{lemma}\label{lem:different}
The set of geometric branch values of the linear and projective torsion fields lies in a fixed finite set. At each such place, the different exponent divided by the ramification index is bounded independently of the level.
\end{lemma}

\begin{proof}
Outside the zeros of $a_r$ and the poles of the coefficients, with infinity included in the inspection, good reduction and simple-root lifting give trivial local action. At a remaining place let $\cM=\cL(\phi[\lambda])$. In the notation of Lemma~\ref{lem:uniformization},
\[
 \cM=\cL(z_i:1\le i\le r-\rho),\qquad \psi_\lambda(z_i)=\theta_i.
\]
Indeed, the classes of the $z_i$ and the good torsion generate \eqref{eq:uniformization}, and a displacement of $z_i$ in $\Lambda\cap\psi[\lambda]$ is zero. Thus $I=\Gal(\cM/\cL)$ embeds via displacements in the product of $r-\rho$ copies of $\psi[\lambda]$. Every character $I\to\F_p$ extends linearly to that product. For each component interpolate the corresponding map $\psi[\lambda]\to\F_p$ by a polynomial $\ell_i\in\cO_\cL[Z]$ of degree $<q^\rho=|\psi[\lambda]|$, which is possible because all differences between distinct nodes are units. The polynomial $\ell_i(Z_1+Z_2)-\ell_i(Z_1)-\ell_i(Z_2)$ vanishes on $\psi[\lambda]^2$ and has degree $<q^\rho$ in each variable, so it is zero by two applications of the root bound. An additive polynomial has only $p$-power exponents (expand binomially, using $(1+Z)^j=\prod_l(1+Z^{p^l})^{j_l}$ for the base-$p$ digits $j_l$ of $j$). Thus $\deg\ell_i\le q^\rho/p$ if $\ell_i\ne0$. Vanishing on $\psi[\lambda]$ and the unit leading coefficient of $\psi_\lambda$ give
\[
 \ell_i^p-\ell_i=\beta_i\psi_\lambda,\quad \beta_i\in\cO_\cL,\qquad
 \omega=\sum_i \ell_i(z_i),\quad \omega^p-\omega=\sum_i \beta_i\theta_i.
\]
The displacement of $\omega$ is the character. The pole order of the right side is at most $B=\max(\{0\}\cup\{-v_\cL(\theta_i)\}_i)$.

In an Artin--Schreier equation over $\cL$ one can subtract $\beta_0^p-\beta_0$ from the right side to lower any positive pole order divisible by $p$, by lifting a $p$th root of the leading residue. An integral right side gives a trivial extension by simple-root lifting. Otherwise the final pole order $\mu\le B$ is prime to $p$, the root $\omega'$ has valuation $-\mu/p$, and the degree and ramification index are $p$. For a uniformizer $\varpi$ of $\cL$ take integers $i,j$ with $1\le j<p$ and $ip-j\mu=1$. Then $\varpi^i(\omega')^j$ is a uniformizer upstairs. Translation of $\omega'$ by a nonzero constant changes it by an element of normalized valuation $1+\mu$, by binomial expansion. Thus the sole lower and upper break is $\mu$.

All the local fields here have algebraically closed residue field, and all the extensions are totally ramified. Since characters separate $I$, the passage of upper groups to quotients (\S\ref{sec:differents}) gives $I^v=1$ for $v>B$. By \eqref{eq:upper-different},
\[
 \dbar_{\cM/\cL}=1-|I|^{-1}+\int_0^\infty (1-|I^v|^{-1})\,dv\le 1+B.
\]
The tower rule gives $\dbar_{\cM/\cK}=\dbar_{\cL/\cK}+\dbar_{\cM/\cL}/e_{\cL/\cK}$. The same rule and nonnegativity bound the normalized different of any intermediate extension of $\cK$, including the local projective field.
\end{proof}

\section{Determinants and the two monodromies}\label{sec:determinant}

We use the determinant to pass from the arithmetic image to the geometric projective group.

\begin{lemma}\label{lem:determinant}
For both constructions, the geometric linear determinant image is exactly $\F_p^\times$ at every level.
\end{lemma}

\begin{proof}
We first show that the geometric determinant image contains $\F_p^\times$, which suffices for the projective image. At a zero of $u$ the lattice has rank one over $A$, and $G_\cK$ acts on it via a fixed character $\chi:G_\cK\to A^\times=\F_p^\times$. The good part in \eqref{eq:uniformization} is fixed, so $\det=\chi$ at every level. At level $T$ the last segment of the Newton polygon joins $(p^{r-1},0)$ to $(p^r,1)$. Equivalently, the reduction has $p^{r-1}$ simple roots, all lifting uniquely, so there are roots of negative valuation, and for negative valuation the only possible competing dominant terms have indices $r-1$ and $r$. The valuation must be $-1/(p^{r-1}(p-1))$, so the order of the local image is divisible by $p-1$. The kernel of $\chi$ acts by translations, of $p$-power order in the image, which forces $|\chi(G_\cK)|=p-1$. This also covers $p=2$.

For the reverse inclusion work over $k(x)$, put $\bar T=T\bmod\lambda\in\F_q\subset k$ and $\bar T_i=\bar T^{p^i}$, with indices modulo $f$. For a torsion vector $v$ write $w_i(v)$ for the result of applying the $\bar T_i$-projector of $\phi_T$ on $\phi[\lambda]\otimes_{\F_p}k$ to $v\otimes1$ and evaluating $z\otimes c\mapsto cz$ in an algebraic closure. The projector is $\prod_{j\ne i}(\phi_T-\bar T_j)/(\bar T_i-\bar T_j)$ on this tensor space. Thus $\sum_i w_i(v)=v$, and scaling $v$ by a scalar of $A/\lambda$ scales $w_i$ by its $i$th embedding. Raising the coefficients of the projector to the $p^j$th power shifts its index by $j$, so expanding $\phi_T$ on the first tensor factor gives
\[
 (\bar T_i-t)w_i(v)=\sum_{j=1}^r a_j w_{i-j}(v)^{p^j}.
\]
Set $\mathbf w_i(v)=(w_i,w_{i-1}^p,\ldots,w_{i-r+1}^{p^{r-1}})^t$. Then $\mathbf w_i=M_i\mathbf w_{i-1}^{(p)}$, where $M_i$ has first row $(a_1,\ldots,a_r)/(\bar T_i-t)$ and subsequent rows the first $r-1$ coordinate rows, so $\det M_i=(-1)^{r-1}a_r/(\bar T_i-t)\ne0$. Each $\mathbf w_i$ is injective by the recurrence and the sum identity, and it scales by the $i$th embedding. Iterating around the cycle gives $\mathbf w_i=\widetilde M_i\mathbf w_i^{(q)}$ for an invertible $\widetilde M_i$. Images of an $\F_q$-basis are linearly independent even over the algebraic closure. In a shortest dependence normalize one coefficient to $1$, take $q$th powers, multiply by $\widetilde M_i$ and subtract. Minimality forces every coefficient into $\F_q$, contrary to injectivity.

The determinant $\Delta$ of these basis columns satisfies $\Delta^{q-1}a_r^{(q-1)/(p-1)}\in k^\times$, by multiplying the Frobenius-twisted determinants around the cycle. Consequently $\Delta^{p-1}a_r\in k^\times$. The geometric Galois group acts on $\Delta$ through the $i$th embedding of the linear determinant, since it fixes all coefficients of the projectors. The determinant therefore has order dividing $p-1$.
\end{proof}

\begin{lemma}\label{lem:monodromy}
For all sufficiently large levels the geometric linear image is the subgroup of $\GL_r(q)$ of matrices with determinant in $\F_p^\times$. For $f$ as in Theorem~\ref{thm:fixedrank}, both projective images are $J$ and the projective field is regular over $K_0$.
\end{lemma}

\begin{proof}
Let $\Gamma$ be the geometric linear image, normal in the arithmetic one by constant base change, as purely inseparable constant extensions do not change separable Galois groups. Lemmas~\ref{lem:image} and~\ref{lem:wild} give a noncentral $p$-subgroup of $\Gamma\cap\SL_r(q)$ and the normality of this intersection in $\SL_r(q)$, and therefore the surjectivity of the intersection onto the simple group $\PSL_r(q)$. We recall the group facts. The elementary matrices generate $\SL_r(q)$ by the proof of Lemma~\ref{lem:groups}, and $\SL_r(q)$ is perfect by \eqref{eq:commutator}. Its projective image acts faithfully and doubly transitively on lines, because two independent representatives can be sent to any other such pair by correcting the determinant on a third basis vector. A nontrivial normal subgroup is transitive in this action, since its orbits form an invariant partition. The stabilizer of $\langle e_1\rangle$ normalizes the abelian group of images of $1+e_1\ell$ for linear forms $\ell$ with $\ell(e_1)=0$, and the conjugates of this group generate, by the elementary matrices. Modulo a transitive normal subgroup every element is represented by an element of that stabilizer, so all these conjugate subgroups have the same image. The quotient is abelian and perfect, hence trivial. This proves simplicity. Now $\SL_r(q)$ is the product of $\Gamma\cap\SL_r(q)$ and its scalar center, so perfectness gives $\SL_r(q)\le\Gamma$. Lemma~\ref{lem:determinant} proves the linear formula.

The quotient $J/S$ is $\F_q^\times/(\F_q^\times)^r$ by the determinant modulo scalars. Since $p^f\equiv p\pmod{r_0}$ and $p\nmid q-1$,
\[
 D_0\coloneqq\gcd(r,q-1)=\gcd(r,p-1),\qquad
 (q-1)/(p-1)=1+p+\cdots+p^{f-1}\equiv f\equiv1\pmod{D_0}.
\]
A generator of $\F_p^\times$ is the $(q-1)/(p-1)$th power of a primitive element of $\F_q^\times$ for a suitable choice of generator, and its class generates the quotient. Thus the geometric projective image is $J$, and so is the arithmetic one. The congruence on $f$ is needed here. For $p=3$, $r=4$ and $f=2$ the quotient has order $4$ and the power is $4$, so the constant determinant image has index $4$ in that quotient.

Let $E$ be the fixed field of the kernel of the projective representation. Equality of the arithmetic and geometric images gives $[Ek(x):k(x)]=[E:H]$, so $E$ and $k(x)$ are linearly disjoint over $H$. Together with the rationality of $H/K_0$ this implies that $E\otimes_{K_0}k$ is a domain, which proves regularity. We now extend constants to $K_0^\perf$ and normalize the projective line in the resulting function field. The normal projective curve is smooth because the ground field is perfect, and geometrically connected by regularity. By functoriality of normalization (\S\ref{sec:models}) the field automorphisms extend to the curve, so all $|J|$ geometric deck maps are defined over $K_0^\perf$. In case~\ref{item:special} this field is $K_0$ itself.
\end{proof}

For either module the image argument excludes only finitely many primes, hence primes of bounded degree. There are levels of degree $f$ for every larger $f$, because a generator of the cyclic group $\F_{p^f}^\times$ does not lie in a proper subfield, so its minimal polynomial has degree $f$. In case~\ref{item:special} one can instead use the translated generator of Lemma~\ref{lem:image} to make the arithmetic linear image full. For $f$ as in Theorem~\ref{thm:fixedrank} and sufficiently large, \emph{any} level of degree $f$ gives the projective equality. When the arithmetic linear image is full and $f>1$, the geometric linear image has index $(q-1)/(p-1)$ in it by Lemma~\ref{lem:monodromy}. It is the passage to the projective quotient, not an equality of linear images, that removes the constant extension.

\section{Genus, moves and crossing}\label{sec:genus-moves}

We relate the genus of each cover to the order of its deck group and describe the classes and crossings of the resulting systems, in the sense of \S\ref{sec:classes}.

\begin{theorem}\label{thm:classes-fixedrank}
In each family of Theorem~\ref{thm:fixedrank} there are symmetric sets of graphs of deck transformations with $a=1$, $R=0$, $d\le4$ and class map $\pi$. If $p=2$ or $r\ge5$, three moves suffice and are minimal among symmetric generating sets of deck transformations. For odd $p$ and $r=3,4$ four moves suffice. For every threshold
\[
 D_0=\gcd(r,p-1)\le b<|J|
\]
the crossing is the original regular action with distinguished simple factor $S$ of absolute rank $r-1$. In particular this applies eventually to any fixed $b\ge p-1$. We have
\[
 n=|J|=q^{r^2-1}\prod_{i=2}^r(1-q^{-i}),\qquad
 n\delta=2g-2=\cN-4,\qquad n\asymp \cN\asymp g\asymp q^{r^2-1}.
\]
\end{theorem}

The proof is given at the end of Section~\ref{sec:sharpness}.

\begin{lemma}\label{lem:genus}
For the smooth projective cover of Lemma~\ref{lem:monodromy}, $p^2-2\le (2g-2)/|J|\le C$ uniformly in the chosen levels.
\end{lemma}

\begin{proof}
Apply \eqref{eq:hurwitz} to the geometric function fields. The base has genus zero, and over each branch value $x_0$ there are $|J|/e_{x_0}$ points with the same different exponent $\mathfrak d_{x_0}$, by Galois transitivity (\S\ref{sec:models}). Hence
\[
 (2g-2)/|J|=-2+\sum_{x_0} \mathfrak d_{x_0}/e_{x_0}.
\]
Lemma~\ref{lem:different} bounds the sum above. At each of the $p^2$ simple zeros of $h$, Lemma~\ref{lem:wild} gives a nontrivial first ramification group $I_1$, so Hilbert's formula gives $\mathfrak d_{x_0}\ge(e_{x_0}-1)+(|I_1|-1)\ge e_{x_0}$. This proves the bound. As $J$ contains the image of the root subgroup $X_{12}(\F_q)$, of order $q$ and meeting the scalars trivially, $|J|\ge q\to\infty$, so $g\asymp |J|\to\infty$.
\end{proof}

\begin{lemma}\label{lem:generators-pgl}
For all $q=p^f$ and $r\ge3$, $J$ has a symmetric generating set of size at most four, and of size three for $p=2$ or $r\ge5$.
\end{lemma}

\begin{proof}
Choose $\xi$ primitive in $\F_q^\times$, put $\zeta=(-1)^{r-1}\xi$, and let $\Omega e_i=e_{i+1}$ for $i<r$ and $\Omega e_r=\zeta e_1$, so that $\det\Omega=\xi$ and $\Omega^r=\zeta$. The first paragraph of the proof of Lemma~\ref{lem:generators-gl} uses only that $\xi$ generates the multiplicative group of the field, and it applies for $m=r\ge3$: for $r=3$ the path $3\to1\to2$ already consists of the wrap edge and the edge $(1,2)$. Thus $\Omega$ and $X_{12}(1)$ generate $\GL_r(q)$. For odd $p$ and $r\ge5$ the second paragraph of that proof shows that $\Omega$ and the involution $\iota=X_{12}(1)\diag(-1,1,-1,1,\ldots,1)$ generate as well. Project to $J$ and adjoin inverses. This gives the symmetric set $\{\Omega^{\pm1},X_{12}(1)^{\pm1}\}$ of size at most four, of size three in characteristic two, where $X_{12}(1)$ is an involution, and the set $\{\Omega^{\pm1},\iota\}$ for odd $p$ and $r\ge5$. In both cases of size three the shift has projective order $r\ge3$, and the nontrivial involution is different from either shift.
\end{proof}

\begin{lemma}\label{lem:deck-graphs}
In each family the graphs of the symmetric set in Lemma~\ref{lem:generators-pgl} have $R=0$ and $a=1$. All classes are fibres of $\pi$ with generic size $|J|$. The same sizes hold on transporting nonzero dual vectors for the natural pullback line bundle. A symmetric set generating the deck group has at least three nonidentity members.
\end{lemma}

\begin{proof}
Each graph is integral and both its projections are isomorphisms. Thus each graph contributes one to $d$ and zero to $R$, as in the proof of Theorem~\ref{thm:three-moves}: the wild different in Lemma~\ref{lem:genus} belongs to $\pi$, \emph{not} to a projection of a graph. In case~\ref{item:generic} the field $K=\F_p(T)$ witnesses $a=1$, and $x$ is a coordinate on the quotient, not another parameter of descent. In case~\ref{item:special} use $K=\F_p$. After a finite extension of constants this same original field of definition still witnesses $a=1$, whereas if one specifies $K=\F_{p^j}$ instead, its degree over the prime field is $j$.

Paths apply precisely the words in the generators, so classes are the orbits of $J$, which are exactly the geometric fibres of the Galois quotient. Indeed, on a finite quotient different orbits of geometric points are separated by invariant functions, by the argument of \S\ref{sec:models} applied on an invariant affine preimage of a base open set containing the fibre. This works after algebraically closed extension since invariants commute with flat field extension, being a kernel. The unramified fibres are regular $J$-sets and all other fibres have size at most $|J|$. Thus $n=|J|$, and the class map is separable and its own Galois closure. On $\pi^*\cO_{\PP^1}(1)$ use the identifications induced by $\pi\circ j=\pi$ for $j\in J$, as in the proof of Theorem~\ref{thm:three-moves}. The transported vector depends only on the endpoint, and every return acts as the identity, even over a branch value. Thus the orbit on such weighted points maps bijectively to the ordinary class.

A symmetric set of size at most two generates a cyclic group or consists of two involutions $y,y'$. In the latter case $\langle yy'\rangle$ is cyclic and normal of index at most two, since $y$ inverts $yy'$ and $y'=y(yy')$. Both possibilities are solvable, whereas $J$ contains the nonabelian simple group $S$ by Lemma~\ref{lem:monodromy}. This proves minimality whenever three moves were exhibited.
\end{proof}

\begin{lemma}\label{lem:crossing}
In either family, for $D_0\le b<|J|$ the crossing has $W=X_k$, $J'=J$ and distinguished factor $S$, with multiplicity one. All wild subgroups lie in $S$.
\end{lemma}

\begin{proof}
The centralizer of $S$ in $J$ is trivial. A linear lift commuting projectively with an elementary transvection conjugates it to a scalar multiple, and the sole eigenvalue $1$ forces the scalar to be $1$. Commuting with all off-diagonal matrix units forces a matrix to preserve each coordinate line (their images) and to have equal diagonal entries. Thus the lift is scalar. If $J_0\triangleleft J$ does not contain $S$, simplicity gives $J_0\cap S=1$, whence $[J_0,S]=1$ and $J_0=1$. Consequently $S$ is the unique minimal nontrivial normal subgroup and is characteristic. In particular it is invariant under all marked arithmetic lifts, which act by automorphisms on the geometric group. This projective special linear group is of type $A_{r-1}$: the diagonal torus of determinant one has dimension $r-1$, and the off-diagonal root characters are the ratios of pairs of coordinates, with simple roots the successive ratios. Passing to the finite central quotient does not change the rank.

The regular action of $J$ has $[J:J_0]$ orbits under $J_0$, at most $[J:S]=D_0$ for every nontrivial normal $J_0$. Thus the first term with more than $b$ orbits is $1$, and its predecessor must be $S$, since otherwise one could insert $S$. The orbit partition is into singletons and the permutation kernel is trivial. Finally $p\nmid D_0$, so every wild group maps trivially to $J/S$.
\end{proof}

\section{Consequences and sharpness}\label{sec:sharpness}

We deduce lower bounds for the size of wild inertia, prove Theorems~\ref{thm:fixedrank} and~\ref{thm:classes-fixedrank}, and show that the order of growth in the bounded-rank estimate is optimal.

\begin{corollary}\label{cor:orders}
With $p,r$ fixed as in Theorem~\ref{thm:fixedrank}, the two families have the orders asserted in Theorem~\ref{thm:classes-fixedrank}, and at the prescribed values
\[
 |P|\gg g^{1/(r^2-1)}.
\]
For each fixed $j\ge1$, infinitely many genera occur for curves over $\F_{p^j}$ having a rational subgroup $J$ of automorphisms of order comparable to the genus and with the indicated wild inertia for its quotient.
\end{corollary}

\begin{proof}
Counting ordered bases as in the proof of Lemma~\ref{lem:genera} gives $|\GL_r(q)|=\prod_{i=0}^{r-1}(q^r-q^i)$. Dividing by $q-1$ gives the formula of Theorem~\ref{thm:classes-fixedrank}, and the remaining product lies between $\prod_{i=2}^r(1-2^{-i})>0$ and $1$. By Lemmas~\ref{lem:genus}, \ref{lem:deck-graphs} and~\ref{lem:crossing},
\[
 (p^2-2)n\le n\delta=2g-2=\cN-4\le C n.
\]
These inequalities prove the growth assertions. Lemma~\ref{lem:wild} gives $|P|\gg q$, and $g\asymp q^{r^2-1}$ yields the bound in terms of the genus. For the last assertion extend constants in case~\ref{item:special}. Geometric integrality preserves the field degree, and all the original deck transformations remain rational, as in the last paragraph of Section~\ref{sec:three-moves}. The two groups of the extended cover are therefore still $J$. The genus and the geometric inertia are unchanged by extension of constants, and the genera tend to infinity.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:fixedrank} and~\ref{thm:classes-fixedrank}]
The module in each characteristic was fixed in Section~\ref{sec:module}, independently of the level. The image and descent arguments of Sections~\ref{sec:image}--\ref{sec:determinant} give the regular covers at the indicated levels, and the local calculations of Sections~\ref{sec:uniformization} and~\ref{sec:wild} give the asserted inertia, with $|P|\ge cq$ by Lemma~\ref{lem:wild} and $P\subset S$ by Lemma~\ref{lem:crossing}. The estimates and graph constructions of Section~\ref{sec:genus-moves}, together with Corollary~\ref{cor:orders}, give the remaining assertions on genus, generation and crossing.
\end{proof}

\begin{corollary}\label{cor:sharpness}
Consider any collection of systems containing one of these sequences, for example the systems whose distinguished factor at the crossing has absolute rank at most $r_\ast\ge r-1$, with the indicated valency, $a=1$ and $R=0$, with a fixed threshold at least $p-1$. No uniform estimate $n=o(\cN)$, in particular no bound $n=O(\cN^\alpha)$ with $\alpha<1$, holds on the collection. Nor can a uniform lower estimate on the normalized genus at the crossing tend to infinity with $\cN$ or with the size $q$ of the defining field. The same obstructions hold for the original action and for the transported classes of Lemma~\ref{lem:deck-graphs}.
\end{corollary}

\begin{proof}
Along the sequence $\cN$ and $q$ tend to infinity, while $(1-4/\cN)/C\le n/\cN$ and $\delta\le C$. The faithful crossing keeps exactly this action, and the transports keep the same class sizes.
\end{proof}

Thus on any collection as in Corollary~\ref{cor:sharpness} the linear upper bound $n\ll_{p,a,d,r_*}1+g$ and the uniform positive lower bound for the normalized genus at a crossing of bounded rank, proved in \cite[Theorem~4.1]{companion-bounds} for the crossing with threshold $T_p(a,d)$, are optimal in order, provided $T_p(a,d)\ge D_0=\gcd(r,p-1)$, so that Lemma~\ref{lem:crossing} applies with $b=T_p(a,d)$. We obtain both comparisons directly from the adelic image theorems of Section~\ref{sec:image} and the ramification calculations, independently of any general estimate for class sizes or genera. The best constants and the least valency for odd $p$ in ranks three and four remain open. For rational automorphisms, the deck transformations give a subgroup of order comparable to the genus, hence a lower bound of that order for the full group.

\end{document}